\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
\else
  \usepackage{unicode-math}
\fi
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\rad}{\operatorname{rad}}
\title{A piecewise numerical \(abc\) bound implying Beal's conjecture}
\author{Akram Younso}
\date{13 December 2026 (revised)}
\begin{document}
\maketitle
\paragraph{Abstract.}
Let \(R=\rad(abc)\). We show that the universal bound
\(c\le65{,}714R^{3/2}\) suffices for Beal's conjecture, improving
the earlier coefficient \(13{,}418\) at the same exponent.
The new argument uses fixed-exponent Frey comparisons and signed
finite checks in place of the earlier general height census.
We retain the separate four-term lower envelope for positive
primitive power sums, including the independently checked term
\(53000R^{9/7}\). Neither numerical \(abc\) premise is proved.

\begin{theorem}
If \(a+b=c\) is a positive, pairwise coprime triple and each term is a
power of a base at least two with exponent at least three, then
\[
 c>\max\{53000R^{9/7},8750R^{4/3},3300R^{27/20},D R^{105/71}\}.
\]
Here \(R=\rad(abc)\) and \(D=(12^{36}/(7^{21}5^{15}))^{1/71}\).
\end{theorem}
The corresponding implication for Beal follows because two consecutive
nontrivial perfect powers can only be \(8\) and \(9\), by
Catalan--Mih\u{a}ilescu \cite{Mihailescu}, and \(9\) is not a power with
exponent at least three. Two unit inputs cannot have the required sum.

\paragraph{Related work.}
Yao \cite[Sections~1--2]{Yao} also uses numerical bounds to obtain a
conditional result for Beal's conjecture. For the numerical envelope
proved here, we use the signature classifications cited below and the
finite checks documented in the companion release. See also the earlier
numerical implication in \cite{Younso}.

\section{The original \texorpdfstring{\(27/20\)}{27/20} branch}
\paragraph{Classical inputs.}
Reduce exponents to \(4\) or an odd prime dividing them and
sort them as \(i\le j\le k\). Fermat's Last Theorem handles diagonal
signatures. The signed two-cube theorem of Chen and Siksek
\cite[Theorem~2]{CS} handles \((3,3,k)\) with \(3\le k\le 10^9\).
We also remove \((3,4,4)\), using Cohen's signed classification
\cite[Proposition~14.6.6]{Cohen}; \((3,4,5)\) by Siksek and Stoll
\cite{SS}; and \((3,4,7)\) by Poonen, Schaefer and Stoll
\cite{PSS}, whose nonzero square-term bases \(3,71,2213459,15312283,21063928\)
are not squares. For \((3,5,5)\), modularity
\cite{BCDT} discharges the Shimura--Taniyama hypothesis in Poonen's
theorem \cite{Poonen}. We use Bruin \cite[Theorems~1.1--1.2]{Bruin}
for \((4,4,5)\): in his signed \((2,4,5)\) lists the only relevant
nonzero square-term bases in absolute value are \(7,122\), neither a square.
The cited odd powers absorb the sign changes needed in the indicated
classifications.

\paragraph{Uniform cutoffs.}
Put \(M=c\) and \(R=\rad(abc)\). The preceding classifications give
\(1/i+1/j+1/k\le 71/105\): for \((3,3,k)\) the possible violation
requires \(k<105\), and otherwise it can only come from the already
excluded rows with the two smallest exponents \((3,4),(3,5),(4,4)\).
Since \(R<M^{1/i+1/j+1/k}\), the contrary hypothesis implies
\(M^{61/700}<3300\). Using \(3300^{25}<10^{88}\) gives \(M<10^{41}\),
hence \(k\le136\). Now all remaining two-cube signatures fall within the
published exclusion. There are \(5916\) sorted signatures after the
exclusions.

If \(u,v\) are the two input exponents, the factor
\((a/M)^{1/u}(b/M)^{1/v}\) in the upper bound on \(R/M^{1/i+1/j+1/k}\)
is at most
\(\bigl(v/(u+v)\bigr)^{1/u}\bigl(u/(u+v)\bigr)^{1/v}\).
This maximum is increasing in each exponent (pointwise monotonicity
before taking the maximum), so the upper bound with \((u,v)=(j,k)\)
works for each orientation. For \(L=\operatorname{lcm}(i,j,k)\),
the contrary hypothesis now implies
\[
 M^{20L-27(L/i+L/j+L/k)}
 \leq \frac{3300^{20L} k^{27L/j}j^{27L/k}}
             {(j+k)^{27L/j+27L/k}}.
\]
We take the exact integer root after flooring the right-hand side.
The \(110\) nonempty boxes contain \(28\,650\,306\,911\,496\) base pairs
before sieving.

\paragraph{Exact terminal.}
For each row of cutoff \(B\), enumerate \(2\le y\le\lfloor B^{1/j}\rfloor\)
and \(2\le z\le\lfloor B^{1/k}\rfloor\). For \(j=k\) retain only \(y<z\).
Test the sum (when it is at most \(B\)) and absolute difference of
\(y^j,z^k\) for being an exact \(i\)-th power of a base at least two.
The signed difference covers the other two orientations. A hit is
primitive exactly when \(\gcd(y,z)=1\). Complete power-residue and
coprimality tables are necessary filters only. Two compiled builds
with different residue wheels and exact-root procedures each
completed eight disjoint shards and found zero primitive hits in all
\(110\) rows. They share the CRT code. A separate integer-only manifest audit checks
all included cutoffs and omitted signatures using power inequalities,
without extracting roots. The
\href{https://github.com/Aky-lab/beal-from-baker-abc/releases/tag/numerical-envelope-27-20-v1.0.0}{versioned
companion release} gives the verification sources and reproduction instructions.

\section{Extending the four-thirds branch}

The \(8750R^{4/3}\) limb uses the same classifications.
We have \(M^{31/315}<8750\) and \(8750<2^{14}\), so \(k\le142\).
All two-cube rows in this range are therefore again covered by Chen
and Siksek. For each distinct location of the output exponent, let
\(u,v\) be the input exponents, \(L=\operatorname{lcm}(i,j,k)\), and
\(d=3L-4(L/i+L/j+L/k)\). The new premise implies
\[
  M^d\le
  \frac{8750^{3L}v^{4L/u}u^{4L/v}}
       {(u+v)^{4L/u+4L/v}} .
\]
The right-hand side gives an exact cap in that orientation.

The previously verified \(27/20\) row for a signature exhausts
\emph{all} primitive triples in its height box, irrespective of
their radical. Its cap \(B_{\rm old}\) is therefore a lower cutoff
for the incremental search; for an absent row use \(B_{\rm old}=0\).
A separate uniform-height replay, included in the companion, finds
no primitive triple through the cutoff \(C_0\) given by
\[C_0=7\,181\,761\,481\,074\,909\,451.\]

The same classical exclusions leave 1,013 nonempty rows comprising
\(66{,}246{,}597\) base pairs. In each new orientation we search only
from \(\max(2^k,B_{\rm old}+1,C_0+1)\) through the new cap. The
\((3,5,7)\) and \((3,4,11)\) boxes need no extension.

The incremental audit generates 47 nonempty signed orientations.
The general verifier covers 45 of them, including both
\((4,4,7)\) orientations, by exact power-residue filters and
integer Newton roots. These comprise \(38{,}720{,}975{,}906\)
interval pairs before filtering, \(265{,}509{,}771\) after the first
residue wheel, and 369 final exact root tests, with no primitive hit.
A separate implementation with two different residue wheels also
found no primitive hit; it used Gaussian factorization for the
sum of fourth powers and elementary factorization for their
difference.

For the other two orientations, a fourth power is \(Y^5\pm Z^5\).
With \(H=Y\pm Z>0\), the complementary quotient is coprime to \(H\)
away from 5, and has valuation exactly one at 5 if \(5\mid H\), by
the lifting-the-exponent lemma. Thus \(H\) is a fourth power or
125 times a fourth power. Enumerating this linear factor reduces the
two searches to \(2{,}428{,}692\) and \(11{,}375{,}903\) pairs. The
independent verifier finds no primitive hit in either orientation.
The companion includes the old and new verifiers and their exact
inputs.

\section{An additional term of exponent \texorpdfstring{\(105/71\)}{105/71}}
Set \(\alpha=27/20,\ \beta=105/71\) and
\[
 D=\left(\frac{12^{36}}{7^{21}5^{15}}\right)^{1/71}.
\]
Suppose \(c\le D R^\beta\). The first term of the earlier envelope
forces \(R^{\beta-\alpha}>3300/D>2200\). Since \(\beta-\alpha=183/1420\)
and \(2^{80\cdot183/1420}<2200\), it follows that \(R>2^{80}\), and then
\(c>3300R^\alpha>2^{119}\).

Except for \((3,4,11)\) and \((3,5,7)\), the surviving reciprocal sums
are at most \(67/100\). Indeed the two-cube case has \(k>10^9\);
the least remaining third marks in \((3,4,k),(3,5,k),(4,4,k)\)
are respectively \(13,11,7\) after the two named exceptions.
The remaining rows are bounded by
\(\max(1/3+2/7,1/4+2/5,3/5)\).
Consequently \(c^{13/1420}\le c^{1-\beta S}\le D\), contradicting
\(c>2^{119}\) and \(D<3/2\).
For \((3,4,11)\), the input factor \(m(4,11)<5/6\) gives
\(c^{9/3124}\le Dm(4,11)^\beta<5/4\), again impossible
because \(2^{119\cdot9/3124}>5/4\).
On \((3,5,7)\) one has \(S=1/\beta,\ D=m(5,7)^{-\beta}\).
Equality would force the fifth and seventh powers to be inputs in
the ratio \(7:5\); coprimality would make those inputs \(7,5\),
which are not the required powers. Thus the bound is strict.
The new term dominates both previous terms for \(R\ge2^{87}\);
at \(2^{87}\) compare after clearing rational exponents and use
the strict exponent inequalities thereafter. The proof of this
extension adds no census or classification input. The dominance
comparison at \(2^{87}\) also holds against \(53000R^{9/7}\).

\section{An independent term of exponent \texorpdfstring{\(9/7\)}{9/7}}
Suppose \(H=c\le A R^{9/7}\) with \(A=53000\), and put \(B=8750\).
The four-thirds branch proved above gives \(B R^{4/3}<H\).
Since \(4/3-9/7=1/21\), we have
\[
 R<(A/B)^{21},\qquad H<A^{28}/B^{27}<2^{86}.
\]
Thus the largest reduced exponent \(k\) is at most 85 and the signed
classifications of Section~1 apply, including all two-cube rows in
this range. With \(S=1/i+1/j+1/k\), if \(S\le4/7\), then
\(R\le H^S\) gives \(H^{13/49}\le A\). This contradicts the existing
uniform height exclusion \(H>C_0\) in Section~2, since \(C_0^{13}>A^{49}\).

For each remaining orientation let \(u,v\) be the input exponents and
\(L=\operatorname{lcm}(i,j,k)\). The input maximum from Section~1 gives
\[
 H^{7L-9LS}\le
 \frac{A^{7L}v^{9L/u}u^{9L/v}}{(u+v)^{9L/u+9L/v}} .
\]
The left exponent is positive (indeed \(S\le71/105<7/9\)). The
verifier floors the rational right side, checks an integer height cap
by power comparisons, and clips it at \(\lfloor A^{28}/B^{27}\rfloor\).
An orientation can be omitted if its cap is at most the maximum of
\(C_0,2^k-1\), the completed \(27/20\) cap, and the completed \(4/3\)
cap in that orientation. The old searches exhaust whole height windows,
not merely triples satisfying their radical inequalities. Both old caps
can be clipped at the same outer height bound.

The 53 retained orientations give 20 signatures. At the maximum
retained cap in each signature the verifier takes the entire \(y,z\)
base box as in Section~1, testing the sum and nonzero absolute
difference for an exact \(i\)-th power. It enumerates the corresponding
residue classes with necessary power-residue filters and checks
coprimality and integer roots exactly. If \(j=k\) we use \(y<z\);
equality of nonunit bases violates coprimality. There are
\(170\,539\,140\) pairs before filtering and \(43\,698\) exact root
tests, with no primitive hit.
The \href{https://github.com/Aky-lab/beal-from-baker-abc/releases/tag/numerical-envelope-53000-9-7-v1.0.0}{companion release}
contains the verifier and the earlier immutable releases it uses. This
term uses neither Yao's finite computation nor R\'o\.za\'nski's census.
The revised three-halves criterion below uses its own finite checks.

\section{The three-halves criterion}
\begin{corollary}\label{cor:three-halves}
Assume that every positive coprime sum \(a+b=c\) satisfies
\(c\le65{,}714\operatorname{rad}(abc)^{3/2}\).
Then Beal's conjecture holds, with the classification and finite
inputs stated below.
\end{corollary}

For the non-two-cube case, put \(K=65{,}714\) and
\(S=1/i+1/j+1/k\) for the sorted reduced exponents.
As above, \(R<H^S m(j,k)\), where \(H\) is the largest
term and
\[
 m(j,k)=\left(\frac{k}{j+k}\right)^{1/j}
        \left(\frac{j}{j+k}\right)^{1/k}.
\]
It suffices to exclude all heights through \(B\) if
\(1-3S/2\ge0\) and \(K m(j,k)^{3/2}\le B^{1-3S/2}\).
Dropping \(m\) gives a simpler sufficient comparison.
These comparisons are made by clearing denominators and comparing
integer powers.

For two fourth-power marks use Bennett--Ellenberg--Ng
\cite[Theorem~1]{BEN} for the sum at odd prime exponent at least
five, Cao's result as cited in Kihel--Levesque
\cite[Theorem~2.1(i), \(m=0\)]{KL} for the difference, and the
classical signed \((3,4,4)\) classification \cite{Cohen}.
The signed \((3,4,5),(3,4,7)\) exclusions are as above. When the two odd exponents
coincide and the third mark is 3 or 4, we use the cited
\((p,p,3)\) and \((p,p,2)\) results, respectively
\cite[Sections~2.2--2.3]{Rozanski}. This uses the classifications
summarized there, not the general height census. The signed
\((3,5,7)\) classification is due to Chocian \cite{Chocian}.
For \((3,4,11)\) we use the square specialization of Jaswal
\cite[Theorem~A]{Jaswal}; for \((3,4,13)\) we use only the
finite S-unit specialization in \cite[Section~6.229]{YounsoDetailed}.

\medskip
\begin{center}
\begin{tabular}{lc}
Remaining marks & Sufficient height \(B\) or check\\ \hline
\((3,4,17),(3,4,19)\) & \(2^{629},2^{665}\), respectively\\
\((3,4,23)\) & \(2^{276}\)\\
\((3,4,k),\ 29\le k<149\) & \(2^{8k}\)\\
\((3,4,k),\ k\ge149\) & automatic from \(H\ge 2^k\)\\
\((3,5,11)\) & \(10^{85}\)\\
\((3,5,13),(4,5,7)\) & \(2^{185},2^{140}\), respectively\\
\(k\ge128,\ (i,j)\ne(3,4)\) & automatic from \(H\ge 2^k\)\\
remaining marks & integer-generated signed intervals
\end{tabular}
\end{center}

For the \((3,4,k)\) rows with \(k=17,19,23\) or
\(29\le k<149\), the supplement uses the bounded Frey comparison of
Freitas, Naskrecki and Stoll \cite[Lemma~2.3, Proposition~2.4 and
Tables~1--3]{FNS}. It keeps one comparator and one twist throughout
each check. It tests the entire signed \(k\)-th-power base through
\(2^{37}\) and \(2^{35}\) for \(k=17,19\), respectively.
A separate direct check treats \(|w|\le 4096\) for \(k=23\)
and \(|w|\le256\) for every prime \(29\le k<149\); it retains
each good or multiplicative residue allowed by that same comparator
at each auxiliary prime. It leaves no eligible base. There is no
twelfth-power-kernel assumption and no uniform output-base estimate
required for this revision. Dropping \(m\), the contrary hypothesis
gives \(|w|^{k-12}\le65714^8\), since \(H\ge|w|^k\) and
\(1-3S/2=1/8-3/(2k)>0\) in these rows. This proves that the direct
intervals suffice and that \(k\ge149\) is automatic.

At \((3,5,11)\) we use the signed modular and finite certificate
in \cite[Sections~6.228--6.230]{YounsoDetailed}; \(H<10^{85}\)
implies \(|x|<10^{17}\) and \(z<55{,}000{,}000\) in its
notation \(x^5+y^3=z^{11}\) with \(z>0\). No \(abc\) assumption
used elsewhere to derive a height bound is needed to invoke that
certificate on this interval.

The new signed searches check the two special windows
\((3,5,13)\) and \((4,5,7)\) and the remaining intervals
generated by exact arithmetic. For the latter, once \(k\ge128\)
outside the \((3,4)\) row, \(S\le 8/15+1/128\) and
\(H\ge2^{128}\), which suffice with \(m\) replaced by \(1\).
Otherwise the checker generates the finite list after the named
exclusions. The two special searches use Chinese remainder
classes, verify primitivity and test exact integer powers.
As an illustration, the decisive comparison on the chosen
\((4,5,7)\) window is
\[
 65714^{280}7^{84}5^{60}\le2^{4340}12^{144}
            <65715^{280}7^{84}5^{60}.
\]
This certifies the chosen coefficient for that comparison; it is
not an assertion that the corollary is optimal.

For two cubes, Chen--Siksek \cite[Theorem~2, Proposition~2.1
and Lemma~2.3]{CS} leave only a prime \(p>10^9\). As in the previous
version, their normalization \(a+b=U^p/3\), \(a^2-ab+b^2=3V^p\)
gives a positive primitive auxiliary sum \(L^2+3T^2=4V^p\)
with \(L=a-b\), \(T=(a+b)/3\), \(V\ge2\) and radical
less than \(24V^{p/2+3/2}\). The hypothesis of the corollary
at that sum would force
\[
 V^{(p-9)/4}<65714\cdot24^{3/2}/4<2^{21},
\]
a contradiction. This auxiliary step is why we state the
premise for all positive coprime sums. Alp\"oge's announced
rational constants do not imply this premise across the required
range.

\paragraph{Comparison and disclosure.}
Project direction and correspondence: Akram Younso.
\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}.
For every \(R\ge1\), the pointwise envelope of Theorem~1 exceeds
Yao's \(3300R^{9/7}\) criterion \cite{Yao}. It also exceeds the
bound \(\max\{52261R^{9/7},3589R^{4/3}\}\) in version~2
of R\'o\.za\'nski's paper \cite[Corollary~2.3]{RozanskiVtwo}. The change at exponent \(9/7\)
relative to the latter is about \(1.41\%\) in the coefficient. This
comparison is between sufficient pointwise hypotheses. It does not
compare the separate three-halves corollary, which applies its
hypothesis to an auxiliary sum. We prove neither a universal
numerical \(abc\) inequality nor unconditional Beal.
AI systems performed most of the drafting, research assistance and
computational implementation; they are not listed as authors. AI research assistants developed the endpoint transfer and the
three-halves criterion. The two original terms use distinct exact
implementations. The new \(9/7\) verifier and the numerical comparisons were replayed.
The revised three-halves criterion was developed with the AI
research assistant Gamma. The supplement distinguishes the new
finite replays from earlier cited computational and classification
inputs. The checks are not independent
human refereeing or Lean formalization.
The manuscript and original supplements are licensed
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.

\end{document}